\documentclass[11pt]{article}\usepackage{amsmath,amssymb,hyperref,longtable,booktabs,array,calc}\usepackage[margin=2.5cm]{geometry}
\title{Weight-six CSS group lifts $[[$7920,1320,d$]]$ over PSL(2,11): computed distances d = 13 to 17}\author{Aleksandr Gaifi}\date{25 December 2026}\begin{document}\maketitle\begin{abstract}
We give weight-six CSS group lifts $[[7920,1320,d]]$ over $\mathrm{PSL}(2,11)$ built from a published pair-partition template, with computed distances $d$ from 13 to 17. Upper bounds are explicit logical operators; lower bounds rest on recorded exhaustive searches without an independent proof certificate.
\end{abstract}
\section{Construction}\label{construction}

We use the published 5-by-12 pair-partition template of Okada and Kasai
(arXiv:2607.14091; public implementation in the repository
unitaryfoundation/qldpc-challenge, note 348-58-11) and take regular
lifts over PSL(2,11), of order 660. Each check matrix has 3300 rows of
weight six and rank 3300, so every lift below is a binary CSS code with
n = 7920 and k = 1320 (rate 1/6). A lift is specified by four generator
indices in the numbering of the source code.

\section{Distances}\label{distances}

\begin{longtable}[]{@{}lr@{}}
\toprule\noalign{}
Generator indices & d \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
16,107,211,144 & 13 \\
36,1,402,499 & 13 \\
16,43,240,527 & 14 \\
16,43,432,350 & 15 \\
16,50,500,437 & 15 \\
16,17,576,267 & 15 \\
16,31,72,356 & 15 \\
1,127,76,356 & 15 \\
1,18,233,556 & 16 \\
1,158,387,406 & 17 \\
\end{longtable}

These are generator assignments; we do not claim that they give
inequivalent codes.

\section{Method}\label{method}

The lower bounds come from complete enumeration of connected supports up
to weight d-1 in both CSS sectors, with 12 translation anchors per
sector. The upper bounds are explicit logical operators of weight d.~For
d = 16 a second search with a lexicographic pruning rule (at most three
coordinates of a weight-six stabilizer row, three only if they include
its least coordinate) reproduced the exclusion. For the last assignment
the radius-16 exclusion used 2,108,163,081 search nodes over 24 anchors.

Weight-16 witness for 1,18,233,556 (zero-based): 0, 372, 589, 1216,
1320, 1879, 1909, 2013, 2352, 2569, 3199, 3672, 4332, 4519, 4678, 5035.

Weight-17 witness for 1,158,387,406: 660, 1214, 1334, 2159, 2654, 2697,
3077, 3974, 3988, 4118, 4219, 4405, 4754, 5294, 6089, 7317, 7697.

\section{What was checked}\label{what-was-checked}

The script \texttt{verify\_witnesses.py} rebuilds both check matrices
for the d = 16 and d = 17 assignments and confirms row weights, ranks,
commutation, connectivity, k = 1320, and that each witness has zero
opposing syndrome and lies outside the stabilizer row space. The
exhaustive lower bounds rest on the recorded search runs; they were not
re-run for this note and have no independent proof certificate.

\section{Scope}\label{scope}

No claim of peer review, priority, record or optimality. A comparison
with the current literature in this parameter class has not been
completed.

\section{Use of AI}\label{use-of-ai}

This is joint human-AI work directed by the author. AI systems (OpenAI
ChatGPT, Anthropic Claude) produced most of the code, computations and
text.
\end{document}